\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Faltings heights, trace forms and CM isogeny classes},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\Qb}{\overline{\QQ}}
\newcommand{\FF}{\mathbb F}

\newcommand{\AAc}{\mathcal A}

\newcommand{\XX}{\mathcal X}
\newcommand{\PP}{\mathcal P}
\newcommand{\LL}{\mathcal L}
\newcommand{\Ga}{\Gamma_{\QQ}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GSp}{GSp}

\DeclareMathOperator{\trdeg}{trdeg}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ind}{Ind}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Ad}{Ad}
\newcommand{\gLie}{\mathfrak g}

\allowdisplaybreaks[2]
\title{Faltings heights, trace forms and CM isogeny classes}
\author{Christopher D. Long}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We attach a rational trace form to each abelian variety over the
algebraic numbers, using first cohomology of all its conjugates.
These forms have finite rank in a family if and only if only finitely
many simple factors occur up to isogeny. A relation on the forms
gives a multiplicative relation on the exponentials of the stable
Faltings heights modulo algebraic numbers. Under the abelian period
conjecture the ranks agree and give the transcendence degree of the
exponentials. With an additional relative exponential hypothesis
this answers a question of He and Jian about height differences.
For CM varieties the forms recover the Colmez class functions.
In dimension \(g\) we determine the maximum number of CM isogeny
classes of rank at most \(r\) for all sufficiently large \(r\).
We also give a formula for height differences at Weyl points
using the averaged Colmez theorem.
\end{abstract}

\section{The rank of a family}
Fix \(\Qb\subset\CC\). We work over \(\Qb\) unless a different field
is specified. In particular every complex CM isogeny class has
a model over \(\Qb\) \cite[Proposition 7.9]{Mil}.
We count isogeny classes over \(\CC\), without polarizations.
Write \(h(A)\) for the stable logarithmic Faltings height, with
archimedean normalization as in \cite[Definition 9.1.4]{AG}.

In their work on canonical heights, He and Jian
\cite[Theorem 1.7 and \S9]{HJ} also study stable Faltings heights.
They propose a classification for lists of elliptic curves in terms
of isogeny up to Galois conjugacy. In \cite[Open Problem 11.1]{HJ}
they ask how to compute the transcendence degree of
\(\pi,e^{h(A_1)},\ldots,e^{h(A_m)}\) in arbitrary dimension and
when two heights differ by an element of the field of periods.
We give a common linear algebra criterion, making explicit which
directions require transcendence hypotheses. The distinction between
simple factors and their contributions to height already matters in
dimension four. A simple CM fourfold and a product of four elliptic
curves can have the same contribution.

For a finite nonempty list of positive-dimensional abelian varieties
choose a common finite Galois field of definition \(K/\QQ\) of degree
\(n\). Put
\[
 V_i=\bigoplus_{\tau:K\hookrightarrow\CC}H^1(A_i^\tau(\CC),\QQ),
 \qquad V=\bigoplus_i V_i,\qquad
 G=\MT(V),\qquad \mathfrak g=\Lie G .
\]
Here \(G\) is the joint Mumford--Tate group. Use the rational bilinear forms
\begin{equation}\label{eq:forms}
 b_i(X,Y)=\frac1n\tr_{V_i}(XY),\qquad X,Y\in\mathfrak g .
\end{equation}
Their rational rank \(r\) means the dimension of their linear span.
The relations are independent of the choices and persist upon
enlarging the list. For an arbitrary family use the supremum of
the ranks of finite subfamilies.

\begin{theorem}\label{th:finite}
A family has finite rank if and only if the set of simple factors
of its members up to isogeny is finite. If a finite subfamily spans
the forms and its joint group has dimension \(d\), then
\[
        \sum_{S}2\dim S\le 2^d ,
\]
where \(S\) runs over the distinct simple isogeny classes occurring
in the entire family. In fixed dimension, finite rank is equivalent
to finiteness of the set of isogeny classes.
\end{theorem}

Let \(\PP\) be the field generated by ordinary periods. Equivalently,
use the field over \(\Qb\) generated by the entries of comparison
maps on algebraic pairs, including the inverse maps
\cite[Theorem 12.2.1 and Lemma 12.2.4]{HMS}. In particular
\(\log\alpha\in\PP\) for \(\alpha\in\Qb^\times\), with any branch,
by integration of \(dx/x\). We distinguish two hypotheses.
\begin{itemize}
\item[(C)] For an abelian variety \(B/\QQ\), every polynomial over
\(\Qb\) in the entries of the de Rham to Betti comparison on \(H^1(B)\)
vanishing at the actual comparison vanishes on all its left translates
by \(\MT(B)(\CC)\).
\item[(E)] If \(z\) and \(e^z\) are both algebraic over \(\PP\),
then \(e^z\) is algebraic over \(\QQ\).
\end{itemize}
For a given list (C) is needed only for a product of restrictions
of scalars. In the CM case it suffices to assume (C) for varieties
of geometric CM type.

\begin{theorem}\label{th:rank}
For \(q_i\in\QQ\), write \(z=\sum_iq_i h(A_i)\). Then
\[
 \sum_i q_i b_i=0\quad\Longrightarrow\quad
 e^z\in\Qb^\times\quad\Longrightarrow\quad z\in\PP .
\]
Under \textup{(C)} the first implication reverses, and
\[
 \trdeg_{\Qb}\Qb(e^{h(A_1)},\ldots,e^{h(A_m)})=r,\qquad
 \trdeg_{\Qb}\Qb(\pi,e^{h(A_1)},\ldots,e^{h(A_m)})=1+r .
\]
Under \textup{(E)} the second implication reverses even with
\(z\in\PP\) replaced by algebraicity over \(\PP\).
\end{theorem}

Thus under (C) and (E) the answer for differences is equality
of the two forms on the joint Lie algebra. The convention of
\cite[(9.1)--(9.2)]{HJ} adds \((\dim A)\log 2/2\) to \(h(A)\)
and gives the same conclusions. Under (C) alone,
Theorems~\ref{th:finite} and~\ref{th:rank} characterize families
having only finitely many distinct simple factors by finite
transcendence degree of their height exponentials.

The two directions of Theorem~\ref{th:rank} have different proofs.
The determinant of the holomorphic subspace gives a character of
a parabolic subgroup. On an open orbit the character determines
the full volume polynomial up to a scalar. Deligne's theorem on
absolute Hodge cycles then gives the first implication.
For the converse it suffices to evaluate on the parabolic itself.

\subsection{Counting CM classes}
For a CM variety \(A\), let \(a_A\) be its Colmez class function,
normalized by \(a_A(1)=\dim A\), as in Section~\ref{sec:fun}.
The rational relations among these functions are precisely the
relations among the \(b_i\).

Let \(M_g(r)\) be the largest number of distinct isogeny classes of
CM abelian varieties of dimension \(g\) for which
\(\dim_{\QQ}\langle a_A\rangle\le r\). We take \(g,r\ge 1\).
Write \(I_r=\{0,\ldots,r-1\}\) in binary in a vector space over
\(\FF_2\) of any sufficient dimension, and \(P_j(r)\) for the number
of affine \(j\)-planes contained in \(I_r\).

\begin{theorem}\label{th:count}
For fixed \(g\), \(M_g(r)\) is finite. For \(g\le3\) it equals
\(\binom{r+g-1}{g}\) for all sufficiently large \(r\).
For \(g\ge4\),
\[
 M_g(r)=\binom{r+g-1}{g}
   +P_2(r)\binom{r+g-5}{g-4}+O_g(r^{g-2}).
\]
For every \(g\) there is an exact formula for all sufficiently large
\(r\), given in Theorem~\ref{th:exact}.
\end{theorem}

The binomial term counts products of elliptic curves. For \(r\) a
power of two, \(P_2(r)=r(r-1)(r-2)/24\). The first correction comes
from simple fourfolds, each with the same class function as a product
of four distinct CM elliptic curves. For simple varieties alone, we
obtain a bound with a much smaller exponent in
Proposition~\ref{prop:simple}.

\subsection{CM points on a special subvariety}
For the last part of the paper we use a third, separate hypothesis.
\begin{itemize}
\item[(A)] For pairwise distinct totally odd, absolutely irreducible
Artin representations of \(\Ga=\Gal(\Qb/\QQ)\) realizable over
\(\QQ\), the numbers \(J(\chi)=L'(0,\chi)/L(0,\chi)\) are
algebraically independent over \(\PP\). We use the finite
\(L\)-functions.
\end{itemize}

Section~\ref{sec:inputs} describes the proposed inputs to (C),
(E) and (A). In particular we distinguish the period assertion
from the assertion about logarithmic derivatives in Paper XXIX
of OpenAI \cite{OA}. We have not independently verified the proofs
of the recent proposed transcendence theorems. All applications
of those assertions are conditional.

\begin{theorem}\label{th:height}
Assume \textup{(A)}. Every nonempty analytic open subset of a
positive-dimensional special subvariety of \(\AAc_g\) contains a
dense sequence of CM points with algebraically independent heights
over \(\PP\). For a constructible subset \(X\subset\AAc_g(\CC)\),
the CM points in \(X\) are finite if and only if
\[
 \trdeg_{\PP}\PP\bigl(h(A)\mid [A]\in X,\ A\text{ of CM type}\bigr)<\infty .
\]
\end{theorem}

Here \(\AAc_g\) is the moduli space of principally polarized abelian
varieties. Theorem~\ref{th:height} uses an unconditional formula
for differences at Weyl points, Theorem~\ref{th:difference}.
The formula needs only averaged Colmez. Constructibility matters.
A single CM isogeny class can supply infinitely many points with
heights in the field generated over \(\PP\) by one height.

\section{The Lie algebra and the simple factors}\label{sec:trace}

Enlarging \(K\) repeats every labelled summand with the same
multiplicity. This leaves \eqref{eq:forms} unchanged. Two models
of the same variety become isomorphic after such an enlargement,
and the same argument with an isogeny applies to isogenous varieties.
Here we use full faithfulness under extension of algebraically
closed fields \cite[Proposition 7.9]{Mil}. For a sublist, the image
of \(G\) is the joint group of the sublist by minimality of both
Mumford--Tate groups. The resulting Lie map is surjective, so
pullback preserves and reflects all linear relations. These
observations also show that the forms add on products.

Put \(F=V^{1,0}\). Let \(\mu:\mathbf G_m\to G_\CC\) act on
\(F\) by \(t\) and on \(\overline F\) by \(1\). Let \(D\) be
its derivative at the identity, the projection onto \(F\).
We use the cohomological convention in which the Tate line
\(\QQ(-1)\) has \(\mu\)-weight one. The group \(G\) is connected
and reductive. Polarizations on the summands give one common
similitude character \(\lambda\) since all maps to the Tate line
are Hodge tensors. This line is already a subquotient of
\(V^{\otimes 2}\). See \cite[\S3, in particular Propositions
3.4 and 3.6]{Del}.

\begin{lemma}\label{lem:basis}
The Lie algebra \(\gLie_\CC\) is spanned over \(\CC\) by the
idempotents
\[
       \Ad(g)\sigma D,\qquad g\in G(\CC),\quad
       \sigma\in\operatorname{Aut}(\CC).
\]
\end{lemma}
\begin{proof}
Use the rational structure on \(V\) when applying \(\sigma\).
The algebraic subgroup generated by all the \(\sigma\mu(\mathbf G_m)\)
is defined over \(\QQ\) by descent. Indeed in each degree its ideal
is invariant under all automorphisms of \(\CC\), so its reduced
row echelon basis has rational coefficients. By minimality this
subgroup is \(G_\CC\). A finite product of the indicated tori has
dense image. To see this, choose a product with image closure of
largest dimension. The closure is irreducible, and right multiplication
by each torus preserves it by maximality. It therefore contains the
generated subgroup. In characteristic zero the product map has
surjective differential somewhere. After translation to the identity
its differential takes values in the span in the statement.
\end{proof}

Let \(P\) be the identity component of the stabilizer of \(F\)
in \(G_\CC\). This is the parabolic for the nonnegative grading
of \(\Ad\mu\). Each \(V_i\) and even each labelled conjugate summand
is preserved by \(G\), since the corresponding rational projector
is a Hodge endomorphism. Put
\[
 F_i=F\cap (V_i)_\CC,\qquad
 \delta_i(p)=\det(p|F_i)\quad(p\in P).
\]
We write characters additively in their character group.

\begin{lemma}\label{lem:character}
The \(\delta_i\) have exactly the rational relations of the \(b_i\).
Moreover \(\lambda|_P\) is independent of their span.
\end{lemma}
\begin{proof}
For \(Y\in\Lie P\) the differential of \(\delta_i\) is
\(\tr_{F_i}(Y)=n b_i(D,Y)\). These differentials detect character
relations since \(P\) is connected. On the remaining part of
\(\gLie_\CC\), of degree \(-1\), \(b_i(D,-)\) vanishes by the
block decomposition. Thus for any relation of characters the
corresponding rational linear combination of the trace forms
has \(D\) in its radical. The radical is defined over \(\QQ\)
and stable under the adjoint action, so Lemma~\ref{lem:basis}
makes it the whole Lie algebra. The reverse implication follows
from the same differential formula.

On \(\mu(t)\) and on \(t\,\mathrm{id}_V\) the characters
\(\delta_i\) take the same values \(t^{n\dim A_i}\).
Both cocharacters lie in \(P\), since the scalar cocharacter
is \(\mu\bar\mu\). The values of \(\lambda\) are \(t\)
and \(t^2\), respectively.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:finite}]
If only finitely many simple factors occur, additivity and
isogeny invariance suffice. Conversely, in a family of finite
rank choose a finite subfamily attaining that rank. Let \(G_0\)
be its group and \(d=\dim G_0\). Enlarge this subfamily by
any finite number of members and use the notation \(V,G,\gLie\)
for the enlarged list. Each of the forms \(b_i\) is pulled back
from \(\Lie G_0\). Thus the kernel of \(\gLie\to\Lie G_0\)
lies in the radical of
\[
              (X,Y)\longmapsto\tr_V(XY)=n\sum_i b_i(X,Y).
\]
This trace form is nondegenerate. On a compact real form of
\(\gLie_\CC\), use a positive definite Hermitian metric invariant
under the corresponding compact subgroup. The matrices are
skew-Hermitian and the trace of the square is strictly negative
for each nonzero matrix. Hence the Lie map is an isomorphism.

Let \(R\) be the unital rational associative subalgebra of
\(\End(V)\) generated by \(\gLie\). Over \(\CC\), use
Lemma~\ref{lem:basis} to choose a basis of \(\gLie_\CC\) of
\(d\) idempotents. Products of these in strictly increasing order,
including the empty product, span \(R_\CC\). Indeed, commute
adjacent inversions at the cost of a Lie bracket, which is a
linear combination of basis elements. Induction first on word
length and then on inversions orders the word, and repeated
adjacent letters coalesce. Thus \(\dim_\QQ R\le 2^d\).

Each simple abelian factor \(S\) gives a simple rational \(R\)-module
\(H^1(S,\QQ)\) of dimension \(2\dim S\). To justify this, rational
subspaces stable under \(\gLie\) are \(G\)-stable by connectedness,
hence Hodge substructures. Conversely a rational Hodge substructure
is \(G\)-stable by minimality. The same applies to graphs of maps.
The correspondence between complex abelian varieties up to isogeny
and polarizable rational Hodge structures of this type, contravariant
on \(H^1\), follows by clearing denominators on the lattices
\cite[Propositions 2.4 and 6.1, Theorem 2.12]{Mil}.
In particular nonisogenous simple factors give nonisomorphic
simple modules. Each occurs as a quotient of the left regular
module of \(R\), by applying \(R\) to a nonzero vector.
Its composition series gives the asserted sum bound for the
enlarged list. The bound is uniform over all finite enlargements.
Finally, fixed dimension bounds the multiplicity of every factor.
\end{proof}

\section{The volume polynomial}\label{sec:volume}

Enlarge \(K\) so that all varieties have semistable reduction and
choose an algebraic top form \(\omega_i\ne0\) over \(K\) on each
\(A_i\), of dimension \(g_i\). Let \(B/\QQ\) be the product of
their restrictions of scalars, so \(V=H^1(B(\CC),\QQ)\).
Write \(\beta\) for the comparison from de Rham to Betti cohomology
in degree one. Over \(\Qb\) the labelled summands have de Rham
counterparts, by the splitting of restriction of scalars. The
comparison respects these splittings.

\subsection{All conjugate periods}
Let \(c\) be complex conjugation and \(J\) the rational involution
on \(V\) given by complex conjugation on \(B(\CC)\), extended
\emph{linearly} to \(V_\CC\). It interchanges the summands at
\(\tau\) and \(c\tau\). On the summand at \(\tau\) put
\[
  v_{i,\tau}=\big(\textstyle\bigwedge^{g_i}\beta\big)
                       (\omega_i^\tau).
\]
Here we identify cohomology with the exterior algebra on degree
one. Then \(Jv_{i,c\tau}=\overline{v_{i,\tau}}\), using \(J\)
also for its action on exterior powers. This follows by conjugating
integrals over rational cycles.

For a comparison matrix \(x\) respecting the splittings, replace
\(\beta\) in this definition by \(x\), writing \(v_{i,\tau}(x)\).
Define
\[
 Z_i(x)=\prod_{\tau}
 \left\langle v_{i,\tau}(x)\wedge Jv_{i,c\tau}(x),
                         [A_i^\tau(\CC)]\right\rangle .
\]
This is a polynomial over \(\Qb\). We have
\begin{equation}\label{eq:volume}
        e^{-2nh(A_i)}\in\Qb^\times Z_i(\beta),
                 \qquad Z_i(\beta)\ne0 .
\end{equation}
Indeed the absolute values of the factors are the volume integrals
in the archimedean part of the height. Their phases are fourth
roots of unity. The finite contribution to \(-2nh\) exponentiates
to a rational number by taking ideal norms.
See \cite[Ch.~IV, \S6, pp.~152--153]{AV}, \cite[Definition 9.1.4]{AG}
and the conjugate-period calculation in \cite[(9.1)--(9.4)]{HJ}.
Consequently \(e^{h(A_i)}\) is algebraic over \(\PP\).

\subsection{A dense product}
Conjugation by \(J\) normalizes \(G\). Indeed \(J\) carries
the Hodge morphism to its conjugate and is rational. Let
\(H\subset G_\CC\) be the centralizer of \(J\).
\begin{lemma}\label{lem:open}
The product \(HP\) is dense in \(G_\CC\). For \(a\in H\) and
\(p\in P\) one has
\begin{equation}\label{eq:factor}
       Z_i(ap\beta)=\lambda(a)^{ng_i}\delta_i(p)^2 Z_i(\beta).
\end{equation}
\end{lemma}
\begin{proof}
Conjugation by \(J\) exchanges the degrees \(1,-1\) in the
adjoint grading since \(J\mu J=\bar\mu\) and \(\mu\bar\mu\)
is central. Every element \(X\) of degree \(-1\) can be written
as \((X+JXJ)-JXJ\), with the two terms in \(\Lie H\) and
\(\Lie P\), respectively. There are no other negative degrees
on \(\End(V)\). Thus multiplication has surjective differential
at the identity.

On each conjugate summand, \(p\) acts on the top holomorphic line
by a determinant. Each determinant occurs twice in the product,
once by way of the conjugate summand. This gives \(\delta_i(p)^2\).
As \(a\) commutes with \(J\), it acts on both exterior factors
together by the top determinant. On a polarized summand of dimension
\(2g_i\) this determinant is \(\lambda(a)^{g_i}\), by taking
the \(g_i\)-th power of its alternating form.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rank}]
First clear denominators in a relation, writing the coefficients
as integers \(m_i\). By Lemma~\ref{lem:character} we have
\(\sum_i m_i\delta_i=0\). Evaluation at \(\mu\) gives
\(\sum_i m_i g_i=0\). By \eqref{eq:factor} the rational function
\(\prod_i Z_i^{m_i}\) is constant on \(G_\CC\beta\).

The orbit \(G_\CC\beta\) is defined over \(\Qb\) without any
genericity assumption. Indeed the rational Hodge tensors of \(V\)
cut out \(G\) as their common stabilizer. For each such tensor,
its de Rham counterpart under \(\beta\) is defined over \(\Qb\).
To see this, use polarizations to eliminate duals and the
K\"unneth decomposition on powers of \(B\), retaining Tate twists.
Apply Deligne's theorem on absolute Hodge cycles
\cite[Proposition 2.9, the definitions after Remark 2.10,
Main Theorem 2.11 and \S3]{Del}. The isomorphisms carrying
these de Rham tensors to their Betti counterparts are exactly
the indicated orbit. One can include the Tate line in writing
these equations since its action is determined by a polarization.
Thus a rational function over \(\Qb\) constant there and defined
at \(\beta\) has algebraic value, by evaluation at a \(\Qb\)-point
in its domain. This and \eqref{eq:volume} prove the first
implication. The second follows by taking logarithms. Under (E)
it reverses because \(e^z\) is algebraic over \(\PP\).

Assume now (C). An algebraic value of \(\prod_i Z_i^{m_i}\)
forces that value on \(P\beta\), by clearing denominators.
Hence \(\sum_i m_i\delta_i=0\) by \eqref{eq:factor}, and
Lemma~\ref{lem:character} gives the desired relation of forms.

Retain \(r\) indices with independent forms. The comparison
coefficient of a Tate line \(\QQ(-1)\) is an algebraic multiple
of \(\pi\). It is a polynomial in \(\beta\) obtained by taking
the class of a polarization in degree two and a rational coordinate
nonzero on that line. On \(P\beta\) it scales by \(\lambda\).
A polynomial relation over \(\Qb\) among this coefficient and the
retained \(Z_i\) would persist on \(P\beta\). The different monomials
there are nonzero constants times distinct characters by
Lemma~\ref{lem:character}. Distinct characters are linearly
independent, a contradiction. Using \eqref{eq:volume} gives the
lower bounds. The first implication gives both upper bounds.
\end{proof}

\subsection{What the rank measures}
Suppose \(A\) and \(A'\) have the same dimension and the same
form on the joint Lie algebra. The first implication gives
\(h(A)-h(A')\in\log\Qb^\times\), with no transcendence hypothesis.
More generally, if \(m_1,\ldots,m_s\) form a basis for the
integer kernel of the list of forms, then under (C) all algebraic
relations on the height exponentials in the Laurent polynomial
ring over \(\Qb\) are generated by
\[
           X^{m_j}-\exp\!\left(\sum_i m_{j,i}h(A_i)\right),
             \qquad 1\le j\le s .
\]
Indeed the kernel is saturated. Complete this basis to a unimodular
basis and change the torus coordinates accordingly. The remaining
\(r\) coordinates are algebraically independent by
Theorem~\ref{th:rank}, since the first \(s\) are algebraic.
The criterion determines which monomials have algebraic value.
It does not evaluate those algebraic numbers.

\subsection{A relative consequence}
Let \(F_1\) be the algebraic closure in \(\CC\) of the field
generated by periods of Deligne \(1\)-motives over \(\Qb\) and
convergent multiple zeta values. In particular \(F_1\) contains
\(\pi\), logarithms of nonzero algebraic numbers and all the
exponentials in Theorem~\ref{th:rank}.
Suppose in addition to \textup{(C)} we assume the \(F_1\) case
of the relative inequality of \cite[Theorem 1.1]{LL}, with its
stated hypotheses. Then
\[
    \trdeg_{F_1} F_1(\log\pi,h(A_1),\ldots,h(A_m))=1+r .
\]
Indeed the relative inequality bounds the left side below by the
rational rank of the arguments modulo logarithms of algebraic
numbers, since their exponentials lie in \(F_1\). That rank is
\(1+r\) by Theorem~\ref{th:rank} and its proof. Linear relations
modulo these logarithms give the reverse bound.

\section{The class function of a CM abelian variety}\label{sec:fun}
A CM pair \((E,\Phi)\) consists of a CM field \(E\) of degree \(2d\)
and a subset \(\Phi\) of the set \(\Omega\) of embeddings into \(\Qb\)
choosing one member of every complex conjugate pair. We use \(c\) for
complex conjugation. Take a finite Galois CM field \(K\) containing
all the images and put \(\Gamma=\Gal(K/\QQ)\). The element \(c\)
is central in \(\Gamma\). Define
\begin{equation}\label{eq:col}
 a_{E,\Phi}(\sigma)=
  \frac{1}{|\Gamma|}\sum_{\tau\in\Gamma}
          |\tau\Phi\cap\sigma\tau\Phi|.
\end{equation}
We regard this as a class function on \(\Ga\) by inflation.
It is independent of the choice of \(K\). In the notation of
\cite[(9.1.2)]{AG} it is \(a^0_{(E,\Phi)}\).

A pair is primitive if its type is not induced from any proper CM
subfield. By CM theory \cite[Propositions 3.12 and 3.13]{Mil},
simple CM isogeny classes correspond to isomorphism classes of
primitive pairs. Define \(a_A\) as the sum of \eqref{eq:col} for
the simple factors of \(A\), counted with multiplicities.
One may also use imprimitive pairs in the computation. Induction
of a type multiplies all intersection sizes by the field degree,
and the corresponding rational Hodge structure is the same number
of copies of the original one. The same convention applies to a
product of fields, with the embeddings taken in disjoint union.

Put \(u_A=a_A-\tfrac12\dim A\) and
\(\LL=\sum_p\QQ\log p\subset\PP\), with finite sums understood.
The functions \(u_A\) are odd, that is, \(u_A(c\sigma)=-u_A(\sigma)\).
For any family, the ranks of the \(a_A\) and \(u_A\) agree, since
\(a_A=u_A+u_A(1)\) and \(u_A=a_A-a_A(1)/2\).
The ranks over \(\QQ\) and \(\CC\) agree by rationality of the values.

\begin{lemma}\label{lem:height}
There is a rational linear functional \(H\) on the span of the
class functions \(a_A\) such that \(h(A)-H(a_A)\in\LL\).
For full rings of integers in each CM factor one has equality of
the heights for the product and \(H(a_A)\).
\end{lemma}
\begin{proof}
For a CM factor with full integer action this is the existence
assertion of Colmez \cite[Th\'eor\`eme 0.3]{Col},
in the convention of \cite[Theorem 9.1.5]{AG}.
The latter incorporates the sign and Artin conductor correction
in the functional. Heights are additive for products by the
determinant and volume formula of \cite[Definition 9.1.4]{AG}.
Each factor can be replaced up to isogeny by one with full integer
action by enlarging the lattice. Over a common field of definition
and good reduction, use a top form on the target of an isogeny and
its pullback on the source. At each infinite place the volume
integral is multiplied by the degree. The finite contributions are
rational combinations of logarithms of norms of prime ideals.
This proves the congruence.
\end{proof}

\subsection{The odd constituents}
In the permutation space \(\CC^\Omega\) take the standard Hermitian
form and put \(b=\ind_\Phi-\ind_\Omega/2\).
The space where \(c\) acts by \(-1\) has dimension \(d\) and contains
\(b\). For each irreducible character \(\chi\) let \(b_\chi\)
denote the orthogonal projection to its isotypic summand.
\begin{lemma}\label{lem:pos}
The centered class function for a pair of degree \(2d\) is
\begin{equation}\label{eq:pos}
 u_{E,\Phi}=\sum_{\chi}
       \frac{\|b_\chi\|^2}{\chi(1)}\chi .
\end{equation}
In particular the coefficients are nonnegative real numbers,
and at most \(d\) are nonzero.
\end{lemma}
\begin{proof}
Subtract the constant part in \eqref{eq:col}. This gives the
trace of \(\sigma\) times the average of the rank-one operators
\((\tau b)(\tau b)^*\). This average commutes with \(\Gamma\).
On an isotypic summand it is the identity on the irreducible
factor times an operator on the multiplicity space. Its trace
on that summand is \(\|b_\chi\|^2\), which gives \eqref{eq:pos}.
\end{proof}

Write \(\supp(A)\) for the irreducible characters occurring in
\(u_A\). All of them are totally odd. Positivity implies that the
support of a product is the union of the supports of its factors.
We may compare the supports of any finite number of varieties by
using one common Galois CM field. Inflation preserves irreducibility.

\section{Recovering fields from a few characters}\label{sec:count}
For an integer \(d\ge1\), write \(\nu(d)\) for the number of prime
factors with multiplicity, with \(\nu(1)=0\). Put
\[
 s(d)=
 \begin{cases}
 1+\nu(d)&\text{if }d=1\text{ or }d=2^k,\ k\ge2,\\
 \nu(d)&\text{otherwise}.
 \end{cases}
\]
For a simple CM variety \(A\), let \(K_A\) be the normal closure of
\(\End^0(A)\) in \(\Qb\). We call an imaginary quadratic character
a quadratic character of \(\Ga\) taking the value \(-1\) at \(c\).

\begin{lemma}\label{lem:recover}
If \(A\) is simple of dimension \(d\), then \(K_A\) is the fixed
field of the intersection of the kernels of at most \(s(d)\) members
of \(\supp(A)\). If only imaginary quadratic characters occur, then
\(\End^0(A)=K_A\) is multiquadratic and \(d\) is a power of two
different from two. In this case one can require any specified
member of the support among the chosen characters. Otherwise one can
require a character which is not quadratic.
\end{lemma}
\begin{proof}
Let \(\Omega\) be the \(2d\) embeddings of the primitive pair.
The functions \(\ind_{\tau\Phi}\) separate them. Indeed, equivalence
by equality of all these functions is a Galois-invariant partition.
Its quotient is the embedding set of a subfield, by the correspondence
between transitive Galois sets and fields. Complex conjugation acts
freely on the quotient since it exchanges the two values. The
subfield is CM and the type descends to it, so the partition must
be discrete.

Consider the span of the translates of \(b\). Its irreducible
constituents have exactly the characters in \eqref{eq:pos} with
positive coefficient. For each such character partition \(\Omega\)
by equality of evaluations on the corresponding isotypic subspace
of this span. Each partition is Galois-invariant and separates
conjugate pairs. In fact the evaluation at any point is nonzero
by transitivity and changes sign under \(c\).
If a partition has just two blocks, its subspace consists of odd
functions constant on the two blocks and hence affords an imaginary
quadratic character. Conversely such a character gives just two
blocks, since its translates change values only by sign.

Starting with any one partition, refine strictly by adding
partitions until the common refinement is discrete. All block sizes
at each stage are equal, so each strict refinement multiplies the
number of blocks by an integer greater than one. At most
\(1+\nu(d)\) stages are needed. If some character is not quadratic,
start with it. The first block count is then even and greater than
two, so at most \(\nu(d)\) stages are needed. Every element in the
intersection of the chosen kernels fixes each final block, and
the action on \(\Omega\) has kernel \(\Gal(\Qb/K_A)\). The opposite
inclusion follows from the permutation representation.

If all the characters are quadratic, the faithful Galois group on
\(\Omega\) embeds in a product of groups of order two. Its transitive
action is regular since it is abelian. For \(d=2\) a type in the
four-element group is a two-point set stabilized by a nonzero
translation. It cannot be primitive.
\end{proof}

\begin{proposition}\label{prop:simple}
Among simple CM varieties of dimension \(d\) whose class functions
span a space of dimension at most \(r\), there are \(O_d(r^{s(d)})\)
isogeny classes. The exponent is attained for \(d=1\) and
\(d=2^k\) with \(k\ge2\). Among all CM varieties of fixed dimension
\(g\) there are \(O_g(r^g)\) classes under the same rank condition.
\end{proposition}
\begin{proof}
A basis chosen from the family involves at most \(dr\) characters.
All others in the family are supported on that same list.
Lemma~\ref{lem:recover} gives \(O_d(r^{s(d)})\) possible fields.
For each field the group order is at most \((2d)!\). The number of
subgroups and the number of types per field are therefore bounded
in terms of \(d\). This proves the upper bound. We prove attainment
in Section~\ref{sec:binary}.

For a family in dimension \(g\) use a list of at most \(gr\) characters.
All simple factors use only those characters by Lemma~\ref{lem:pos}.
The preceding argument applies with this list and each \(d\le g\).
Sum over the partitions of \(g\) and use \(s(d)\le d\).
The argument works also for an infinite family of finite rank,
since a finite basis already gives the list.
\end{proof}

\subsection{A loss for every missing quadratic direction}
We now locate the extremal families. Multiply all centered class
functions by two, so a CM elliptic curve contributes a single
imaginary quadratic character with coefficient one.
Work in the complex vector space with the irreducible characters
as coordinate basis. Let \(V\) be the span of the resulting vectors
for a family in dimension \(g\), enlarged if necessary to dimension
\(r\) by adjoining new imaginary quadratic characters. Their supply
is infinite. Let \(\Lambda\) be the set of imaginary quadratic
characters whose coordinate vectors belong to \(V\), and put
\(f=|\Lambda|\), \(b_0=r-f\). The total support of \(V\) contains
at most \(g b_0\) coordinates outside \(\Lambda\), since a basis of
the \(f\) coordinate vectors extends by \(b_0\) of the generators.

\begin{lemma}\label{lem:loss}
Fix \(g\ge2\). For all sufficiently large \(r\), the number of
products of elliptic curves up to isogeny with vector in \(V\)
is at most
\[
 \binom{r+g-1}{g}-c_g b_0 r^{g-1}
\]
for a constant \(c_g>0\) depending only on \(g\).
\end{lemma}
\begin{proof}
Choose \(r\) coordinates giving an isomorphism \(V\to\CC^r\).
They include all of \(\Lambda\). Call the other \(b_0\) chosen
coordinates marked. On this coordinate space define a linear map \(D\)
by taking the omitted coordinates of the inverse image together
with all chosen coordinates which are not imaginary quadratic.
Its columns vanish on \(\Lambda\) and are nonzero at every marked
index. An elliptic product projects injectively, as an isogeny
class, to a nonnegative integer vector \(x\) of sum at most \(g\).
For sum \(g\) it must satisfy \(Dx=0\).

If \(b_0>0\), some real linear functional is nonzero on all the
marked columns. After changing sign it is positive on at least
\(b_0/2\) of them. Among the \(g\)-tuples of indices, take the first
from this positive set and the others from it or \(\Lambda\).
This excludes at least \(b_0 r^{g-1}/(2^g g!)\) multisets from
the \(\binom{r+g-1}{g}\) possibilities of sum \(g\).
For sum less than \(g\), at least one marked index must occur,
since a vector supported on \(\Lambda\) has zero omitted coordinates.
Removing one such index leaves at most
\(b_0\binom{r+g-2}{g-2}\) possibilities including the choice of index.
This proves the assertion, also clear if \(b_0=0\).
\end{proof}

\begin{proposition}\label{prop:reduce}
For fixed \(g\) and sufficiently large \(r\), a maximizing family
consists of all dimension \(g\) isogeny classes supported on a set
of \(r\) imaginary quadratic characters.
\end{proposition}
\begin{proof}
For \(g=1\) the assertion follows from the independent coordinate
vectors. Take \(g\ge2\). A simple factor of dimension \(d\ge2\)
has at most \(O_g(r^{d-1})\) possibilities since \(s(d)\le d-1\).
If its support leaves \(\Lambda\), Lemma~\ref{lem:recover} allows us
to include a character outside \(\Lambda\) among the at most \(d-1\)
needed to recover the field. This leaves \(O_g(b_0r^{d-2})\)
possibilities. An elliptic factor outside \(\Lambda\) has at most
\(g b_0\) possibilities. Consequently products with a nonelliptic
factor and with some support outside \(\Lambda\) contribute only
\(O_g(b_0r^{g-2})\). Indeed we save one power from a nonelliptic factor
and a factor \(b_0/r\) from the outside character, whether or not
they occur together.

Extend \(\Lambda\) to any set of \(r\) imaginary quadratic characters.
All nonelliptic products, including simple classes, supported on
\(\Lambda\) remain available, and all \(\binom{r+g-1}{g}\) elliptic
products on the enlarged set are available. By Lemma~\ref{lem:loss}
this improves the count strictly for large \(r\) if \(b_0>0\).
When \(b_0=0\) every class on the given support can be included.
\end{proof}

\section{The extremal multiquadratic family}\label{sec:binary}
Write quadratic characters additively. Odd ones form an affine
hyperplane over \(\FF_2\). An affine \(k\)-plane \(D\) in it spans a
linear space of dimension \(k+1\) with \(D\) as its odd part. The
multiquadratic field cut out by those characters has this linear
space as its character group. Its Galois group \(G_D\) is the dual
vector space, and \(c\) is the linear form giving the parity.
In particular the field is CM of degree \(2^{k+1}\).

For a finite set \(\Lambda\) of imaginary quadratic characters put
\(n_d(\Lambda)=0\) if \(d\) is not a power of two. For \(d=2^k\)
define
\begin{equation}\label{eq:enumerate}
 n_{2^k}(\Lambda)=\frac{1}{2^{k+1}}\sum_D
 \#\left\{ s:G_D\to\{\pm1\}\ \left|\
 \begin{aligned}
 &s(x+c)=-s(x),\\
 &\supp\widehat s\subset D\cap\Lambda,\\
 &\operatorname{aff}(\supp\widehat s)=D
 \end{aligned}\right.\right\}.
\end{equation}
Here \(D\) runs through the affine \(k\)-planes in the affine span of
\(\Lambda\), and \(\operatorname{aff}\) denotes affine span.
The Fourier coefficient at \(\chi\) is the mean of \(s(x)\chi(x)\),
using the values \(\pm1\) of \(\chi\).
All counts depend only on the affine configuration of \(\Lambda\).
Indeed an affine isomorphism of odd parts extends uniquely to a linear
isomorphism of their spans preserving parity. Any \(I_r\) can be
realized in this hyperplane by translating a binary vector space
of independent real quadratic characters by one imaginary quadratic
character. We write \(n_d(I_r)\) for the resulting count.

\begin{lemma}\label{lem:types}
The number of simple classes of dimension \(d\) supported on
\(\Lambda\) is \(n_d(\Lambda)\). For \(|\Lambda|=r\),
\(n_{2^k}(\Lambda)=O_k(r^{k+1})\).
Writing \(P_j(\Lambda)\) for the number of affine \(j\)-planes in
\(\Lambda\), one has
\[
 n_1=r,\qquad n_2=0,\qquad n_4=P_2(\Lambda),
 \qquad n_8=8P_3(\Lambda).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:recover} the field is multiquadratic.
Identify its embeddings with \(G_D\). A type is the positive set of
a sign function as in \eqref{eq:enumerate}. The translation stabilizer
is the common kernel of the characters in its Fourier support.
The type is primitive exactly when this stabilizer is zero, since
a nontrivial stabilizer would define a proper CM subfield from which
the type is induced. This is equivalent to the affine span condition.
The Fourier support is precisely the support in \eqref{eq:pos}
since \(b=s/2\). Isomorphic pairs for a fixed field differ by
translation, so each primitive orbit has size \(2^{k+1}\).
The field itself is recovered from the span of the support.
Choosing \(k+1\) affinely independent members bounds the number of
possible planes by \(r^{k+1}\).

Split off the \(c\)-direction and specify the signs on a complement
\(\FF_2^k\). Primitivity says that no nonzero translation of this
complement preserves the signs or reverses all of them.
For \(k=0,1\) the counts are immediate. For \(k=2\) or \(3\),
an odd number of negative signs suffices. A period would force
an even count and a reversing translation would force half the
signs negative. An even count fails for \(k=2\). For \(k=3\), two
negative signs admit a period, as do their complements. Four negative
signs form either an affine plane or an affine basis. In the latter
case the sum of the four vectors translates the set onto its
complement, since no pair has that sum. Thus precisely the odd
counts work. No Fourier coefficient on \(D\) then vanishes, since
multiplication by a character on the complement preserves parity
of the number of negative signs. This gives \(8/8=1\) orbit for a
plane and \(128/16=8\) for a three-dimensional flat.
\end{proof}

For \(d=4\), each coefficient of the sign function on its four
characters has absolute value \(1/2\). In \eqref{eq:pos} each
contributes \(1/2\). Thus the simple class and the elliptic product
on the plane have identical class functions. For every \(k\ge2\),
taking just one negative sign gives a primitive type on every
\(k\)-plane. In a full affine space of size \(r=2^m\), the number
of these planes is of order \(r^{k+1}\) for fixed \(k\), by counting
ordered affine bases. This proves the sharpness assertion of
Proposition~\ref{prop:simple}, with arbitrary large \(r\) handled
by the largest power of two at most \(r\). For \(d=1\) use \(r\)
imaginary quadratic fields.

\subsection{An extremum for affine planes}
The following proof uses binary compression, as in
\cite[\S2.3]{EZ}. The numerical upper bound for two-dimensional
planes also appears in \cite[Theorem 3.13]{Flat}. We include the equality
argument because the higher-dimensional CM types depend on the
entire configuration.

\begin{lemma}\label{lem:compress}
Among \(r\)-element subsets of a binary vector space, \(I_r\)
maximizes \(P_j\) for every \(j\). Equality for \(P_2\) forces affine
equivalence to \(I_r\).
\end{lemma}
\begin{proof}
Order the vectors by their binary values. For nonzero \(v\) move
every singleton in a coset of \(\langle v\rangle\) to its smaller
member. The smaller representatives form the linear hyperplane
where the highest nonzero bit of \(v\) vanishes. Project onto it
along \(v\). A \(j\)-plane parallel to \(v\) uses only double cosets,
so its count is unchanged. Every other one is the graph of an affine
function on a projected \(j\)-plane. Empty cosets obstruct it.
Singletons prescribe some values of that affine function. Setting
all prescriptions to zero gives a consistent system of the same
rank. Thus the count cannot decrease. Nontrivial steps decrease
the sum of the binary values, and any gap below a present member
allows such a step. The terminal set is \(I_r\).

Suppose a step preserves the plane count for \(j=2\) and its result
is affinely equivalent to \(I_r\). On the projected set \(S\) of
singleton cosets the original prescriptions have sum zero on every
affine two-plane in \(S\). Indeed each such plane admits the zero
graph after compression, and equality holds for each projected plane.

The set \(S\) is itself affinely equivalent to an initial segment,
possibly empty. To see this, carry the compressed set to \(I_r\)
and the direction to some \(w\). The induced quotient map is affine.
If the highest bit of \(w\) is \(i\), only the last partial block of
length \(2^{i+1}\) can contribute singletons. If at most half full,
they form an initial segment in its lower half. Otherwise they form
the complement of a translate of an initial segment in that half,
also affinely equivalent to an initial segment by reversing all bits.

On a nonempty initial segment any binary-valued function with zero
sum on each two-plane extends affinely. Match the value at zero and
the values at the unit vectors present. For a vector of weight at
least two, toggling two of its nonzero bits, separately and together,
gives three smaller vectors determining its value. This proves the
claim by induction. The affine extension of the prescriptions on
\(S\) defines an affine shear along \(v\) undoing the compression.
Induction backwards from the terminal set proves the equality case.
\end{proof}

\begin{theorem}\label{th:exact}
For fixed \(g\) and all sufficiently large \(r\),
\begin{equation}\label{eq:exact}
 M_g(r)=[z^g]\prod_{2^k\le g}(1-z^{2^k})^{-n_{2^k}(I_r)} .
\end{equation}
For \(g\ge4\) the maximizing sets of \(r\) imaginary quadratic
characters are exactly the affine copies of \(I_r\).
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:reduce} it suffices to maximize the right
side of \eqref{eq:exact} with \(I_r\) replaced by \(\Lambda\).
Indeed simple factors have unique multiplicities in the isogeny
category, so this coefficient counts all products with the given
support restriction.

For factors of dimensions at most eight the maximum follows from
Lemmas~\ref{lem:types} and~\ref{lem:compress}, using nonnegativity
of the generating series. For \(g\ge4\), losing a single affine
plane costs at least \(\binom{r+g-5}{g-4}\) products, counting
just one fourfold and elliptic factors. All contributions with a
factor of dimension \(d=2^k\ge16\) together are \(O_g(r^{g-11})\).
In fact one can choose this factor in \(O_g(r^{k+1})\) ways and
the remaining product in \(O_g(r^{g-d})\) ways, and \(d-k-1\ge11\).
This cannot compensate for one lost plane when \(r\) is large.
In case of equality of plane counts, affine equivalence gives
equality of every \(n_d\). This proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:count}]
Use \eqref{eq:exact}. Each fourfold reduces the exponent of \(r\)
by at least one compared with the same dimension of elliptic
factors. Each larger simple factor reduces it by at least four.
Keeping products with at most one fourfold and no larger factors
gives the two displayed terms.
\end{proof}

\section{The trace pairing for CM varieties}\label{sec:exp}

\begin{proposition}\label{th:exp}
For CM varieties \(A_i\), with \(V,G,D\) as in
Section~\ref{sec:trace}, one has
\begin{equation}\label{eq:pair}
     b_i(D,\sigma D)=a_{A_i}(\sigma)
                         \qquad(\sigma\in\Ga).
\end{equation}
The forms and the functions have exactly the same rational relations.
In particular under \textup{(C)}
\[
 \trdeg_{\Qb}\Qb\bigl(e^{h(A_1)},\ldots,e^{h(A_m)}\bigr)
       =\dim_{\QQ}\langle a_{A_1},\ldots,a_{A_m}\rangle .
\]
\end{proposition}
\begin{proof}
Compute on a simple factor of type \((E,\Phi)\), transporting
the original action of \(E\) to each conjugate. Enlarge \(K\) to
contain the normal closures and fields of definition of all the
endomorphisms and isogenies used. In the rational Betti summand
at \(\tau\), \(D\) is the projector onto the eigenlines labelled
by \(\tau\Phi\). We take the type on \(H^{1,0}\), with the
complement giving the same intersection sizes. These lines are
defined over \(\Qb\), so the action of \(\sigma\) in
\eqref{eq:pair} is well defined. The action fixes the rational
Betti projector to the summand and permutes labels within it.
Thus its contribution to \(\tr_{V_i}(D\,\sigma D)\) is
\(|\tau\Phi\cap\sigma\tau\Phi|\). Averaging and adding gives
\eqref{eq:pair}.

The joint group is a torus, since it preserves the splitting into
CM eigenlines on the individual simple factors. Consequently
Lemma~\ref{lem:basis} says the \(\sigma D\) span \(\gLie_\CC\).
A relation of functions therefore puts \(D\) in the radical of
the corresponding combination of forms. The argument of
Lemma~\ref{lem:character} proves the assertion. Apply
Theorem~\ref{th:rank}.
\end{proof}

For comparison, Gao and Ullmo \cite{GU} study monomial relations
among holomorphic CM periods. In the height problem the product
over \emph{all} conjugates in \eqref{eq:volume} is essential.
For \(N\) distinct CM isogeny classes in dimension \(g\),
Theorem~\ref{th:count} and Proposition~\ref{th:exp} give, under
(C), a transcendence degree of at least \((g!N)^{1/g}-O_g(1)\).
Products of elliptic curves give the leading constant.

\section{A formula for differences at Weyl points}\label{sec:weyl}
We return to the heights themselves. We first isolate the precise
linear consequence needed from the averaged Colmez theorem.

\begin{lemma}\label{lem:ind}
For CM varieties suppose \(a_A-a_{A'}=q\) with \(\dim A=\dim A'\), where \(q\) is
a rational linear combination of characters of rational Artin
representations. Then
\begin{equation}\label{eq:diff}
 h(A)-h(A')\equiv -J(q)\pmod{\LL}.
\end{equation}
Here \(J\) is extended linearly on odd characters.
\end{lemma}
\begin{proof}
Pass to a common finite Galois CM field through which the functions
\(a_A,a_{A'}\) factor. On its group \(\Gamma\) the function \(q\)
is invariant under taking powers coprime to the order of an element.
This holds for rational characters by conjugating eigenvalues in
cyclotomic fields, and passes down to a quotient since an exponent
coprime to the order downstairs can be lifted to one coprime to the
order upstairs. This condition is stronger than just having rational
values. By Artin induction, \(q\) is a rational linear combination of
the permutation characters of \(\Gamma/U\) for cyclic subgroups \(U\).
Indeed these characters are constant on the generators of conjugate
cyclic subgroups. The matrix of their values on one generator for
each conjugacy class of cyclic subgroups is triangular by order,
with nonzero diagonal.

Apply the odd projector \(f(\sigma)\mapsto
(f(\sigma)-f(c\sigma))/2\). For \(c\in U\) the result is zero.
Otherwise it is
\(\psi_U=\Ind_{U\langle c\rangle}^{\Gamma}\epsilon\), where
\(\epsilon\) is trivial on \(U\) and \(\epsilon(c)=-1\).
The corresponding fixed fields give a CM extension
\(E/F\) of a totally real field of degree \(d_U=\psi_U(1)\).
The average over its \(2^{d_U}\) types is
\[
 \bar a_U=\tfrac12(d_U\ind+\psi_U).
\]
Indeed the entries of \(b\) are independent signs divided by two on
one choice from each pair, and opposite on the other entries. The
mean of \(bb^*\) is half the odd projector in the permutation space.
This also follows from \cite[(9.3.1)]{AG}.

Write \(q=\sum_U t_U\psi_U\). Since \(q(1)=0\),
\(\sum_U t_U d_U=0\), whence \(q=2\sum_U t_U\bar a_U\).
The averaged theorem \cite[Theorem A]{AG}, also proved in a different
normalization in \cite[Theorem 1.1]{YZ} with the correction \cite{YZe}, gives
\[
 H(\bar a_U)=-\tfrac12 J(\psi_U)
 -\tfrac14\log|D_E/D_F|-\tfrac{d_U}{2}\log(2\pi).
\]
Here \(D_E,D_F\) are absolute discriminants and Artin formalism
identifies the finite \(L\)-function with the quadratic one over
\(F\). Totally odd constituents have regular nonzero \(L\)-values
at zero \cite[\S9.1]{AG}. The last term cancels in the combination,
while the discriminant terms lie in \(\LL\).
Lemma~\ref{lem:height} proves \eqref{eq:diff}.
\end{proof}

The calculation uses the averaged theorem even for an individual
difference. It does not assume the full Colmez conjecture. For a
recent proposed proof of the latter see \cite[Theorem 1.1 and
Corollary 1.2]{RS}.

\subsection{The torus calculation}
Let \(S\subset\AAc_g\) be a positive-dimensional special subvariety.
Fix a connected component of a Shimura subdatum
\((G,\XX)\) in \(\GSp(V)\) mapping to \(S\), including a fixed
finite adelic translate if needed. Here \(\dim V=2g\).
We use the image group, with its faithful representation.
It contains the scalar torus. Hecke translates change the lattice
up to isogeny and have no effect on \(a_A\) or on \(h(A)\bmod\LL\).
See \cite[\S2.5 and \S\S5.9--5.12]{CO} for the conventions on
special subvarieties and Weyl tori.

For \(x\in\XX\) factoring through a maximal rational torus
\(T\subset G\), let \(w\) be the scalar cocharacter and \(\mu_x\)
the cocharacter acting with weights zero and one on \(V\), with
\(\mu_x+c\mu_x=w\). We use homology and choose the sign giving
these weights. Set \(b=\mu_x-w/2\).
Let \(G^{\rm ad}=\prod_{i=1}^l G_i\) be its decomposition into
\(\QQ\)-simple factors. Up to isogeny the torus gives a direct sum
\begin{equation}\label{eq:tori}
 X_*(T)_{\QQ}=\QQ w\ \oplus Z\ \oplus
                  \bigoplus_{i=1}^l Y_i(T).
\end{equation}
Here \(Z\) is the cocharacter space of the connected center inside
the symplectic group, and the \(Y_i(T)\) are the cocharacter spaces
in the derived group corresponding to the adjoint factors.
The kernel of the similitude on \(T(\RR)\) is compact since it
centralizes the polarized complex structure. Thus \(c\) acts by
\(-1\) on all terms except \(\QQ w\), and its action commutes
with Galois. In particular the splitting field of \(T\) is CM.
The vector \(b\) has no \(w\)-component.

Use the positive definite form
\[
 B(v,v')=\sum_{\alpha}\langle\alpha,v\rangle
                         \langle\alpha,v'\rangle ,
\]
where \(\alpha\) runs over the weights on \(V\) with multiplicities.
It is positive definite by faithfulness, and invariant under Galois
and the absolute Weyl group \(W\). The terms in \eqref{eq:tori}
are orthogonal. For the central terms this follows from \(c\),
and for the other terms from the independent actions of the Weyl
factors. Write \(b_Z,b_i\) for the projections of \(b\), using \(b_i\) locally for a vector.
The vector \(b_Z\) in the fixed central space and the norms of
the \(b_i\) are constant as \(x\) and \(T\) vary in the component.
Indeed the cocharacters are conjugate in \(G(\CC)\). So are the
pairs of cocharacter and containing maximal torus, by conjugacy
of maximal tori in the connected centralizer of a cocharacter.
Inner conjugation fixes the center, respects the simple factors,
and preserves the trace form defining \(B\).

Call \((x,T)\) a Weyl point for this datum if the image of
\(\Ga\) on \(X_*(T)\) contains \(W\). We only use the containing
torus, so we need no equality between \(T\) and the Mumford--Tate
group of the point. Write \(\chi_{i,T}\) for the character on
\(Y_i(T)\). Put
\[
 \lambda_i=\frac{B(b_i,b_i)}{\dim Y_i(T)},\qquad
 R_T=\sum_i\lambda_i\chi_{i,T}.
\]

\begin{theorem}\label{th:difference}
The \(\lambda_i\) are nonnegative rational constants, at least one
positive. At a Weyl point the \(\chi_{i,T}\) are pairwise inequivalent,
absolutely irreducible, totally odd rational Artin characters and
\begin{equation}\label{eq:weyl}
 a_{A_x}=a_{\rm fix}+R_T ,
\end{equation}
where \(a_{\rm fix}\) depends only on the datum and component.
For any two such points one has unconditionally
\begin{equation}\label{eq:heights}
 h(A_x)-h(A_y)\equiv -J(R_T-R_{T'})\pmod{\LL}.
\end{equation}
\end{theorem}
\begin{proof}
Rationality follows from the lattice description. If all the
\(b_i\) were zero, the Hodge cocharacter would be central and its
domain would be a point. For irreducibility, restrict to \(W\).
Each \(Y_i(T)\) is a sum of reflection representations of the
absolute simple factors belonging to \(G_i\). Each summand is
irreducible over \(\CC\). Indeed a nonzero invariant subspace has
a nonzero difference under some simple reflection and so contains
its coroot line. The connected Dynkin diagram gives all the others.
These summands are inequivalent as representations of the product
\(W\), since different factors act nontrivially on them. Galois
permutes the summands for each \(i\) transitively by
\(\QQ\)-simplicity. This proves all assertions on the characters,
using also \eqref{eq:tori} for oddness.

We verify the link with CM types. Each Galois orbit of distinct
weights \(\alpha\) is the embedding set of the field fixed by a
weight stabilizer. Conjugate weights are distinct since
\(\langle\alpha,w\rangle=1\) and
\(\langle\alpha,\mu_x\rangle\in\{0,1\}\).
The field is CM and the weights pairing to one give a type. The
rational representation for an orbit is a sum of copies of this
field, with the torus acting by the weight and its conjugates.
This follows by descent of the weight spaces, or by identifying
the representation over the splitting field and taking invariants.
Its Hodge structure is therefore the indicated type with the
common weight multiplicity. Complementing all choices would give
the same formula.

Let \(\Gamma\) be the Galois group of the splitting field of \(T\).
On each weight the pairing with \(b\) is the centered indicator
of the type. Summing \eqref{eq:col} with the multiplicities gives
\begin{equation}\label{eq:trace}
 a_{A_x}(\sigma)=\frac g2+
       \frac1{|\Gamma|}\sum_{\tau\in\Gamma}
                         B(\tau b,\sigma\tau b).
\end{equation}
By orthogonality, the constant \(g/2\) and the analogous average
on \(Z\) give a fixed class function. On each \(Y_i(T)\), averaging
the endomorphism \(v\mapsto B(b_i,v)b_i\) gives a scalar operator
by absolute irreducibility. Its trace determines the scalar
\(\lambda_i\). This gives \eqref{eq:weyl}.
In the difference the fixed part cancels. Lemma~\ref{lem:ind}
applies and proves \eqref{eq:heights}.
\end{proof}

For \(G=\GSp_{2g}\), \(Z=0\) and \(\lambda_1=1/2\).
The calculation then gives the usual Weyl CM case of the
averaged formula, studied in \cite[Theorem B]{BM}. For more general \(G\)
the central average in \eqref{eq:trace} need not be a rational
linear combination of rational characters. Its constancy is what
permits the use of averaged Colmez. Related torus formulas for
canonical heights, including the contribution of the adjoint
representation, appear in Guo and Zhao \cite[Theorem 1.1 and
\S6.3]{GZ}. We use the stable Faltings height directly.

\begin{corollary}\label{cor:rows}
Under \textup{(A)}, for any Weyl points with tori \(T_0,\ldots,T_m\)
in the chosen component and heights \(h_0,\ldots,h_m\),
\[
 \trdeg_{\PP}\PP(h_1-h_0,\ldots,h_m-h_0)
   =\dim_{\QQ}\langle R_{T_j}-R_{T_0}\mid 1\le j\le m\rangle .
\]
\end{corollary}
\begin{proof}
By \eqref{eq:heights} the differences are linear forms in independent
numbers, up to constants in \(\PP\). Their rational coefficient
matrix has the stated rank in the basis of irreducible characters.
An invertible linear change of variables gives the assertion.
\end{proof}

\subsection{Two checks on the character formula}
For a unitary example, take \(n\ge2\) conjugate pairs above the
embeddings of a totally real field, with Galois action
\(S_n\times\{\pm1\}\) permuting pairs and reversing all signs.
Choose \(k\) positives. For \((\pi,e)\) in this group the centered
class function is
\[
 \frac{(2k-n)^2}{2n}\,e
 +\frac{2k(n-k)}{n(n-1)}\,e\bigl(\#\operatorname{Fix}(\pi)-1\bigr).
\]
Indeed on the odd space the projection to the constant sign vector
has squared norm \((2k-n)^2/(2n)\). Its orthogonal complement is
the standard representation twisted by \(e\). The remaining
squared norm is \(2k(n-k)/n\), and \eqref{eq:pos} divides it by
\(n-1\). For \(k=0,n\) the moving part vanishes.

For a different phenomenon take the degree ten cyclotomic field
\(\QQ(\zeta_{11})\). Write its Galois group additively modulo ten
and take \(\Phi=\{0,1,2,3,4\}\). Complex conjugation is translation
by five. The values of \eqref{eq:col} at the generators \(1\)
and \(3\) are \(4\) and \(2\), respectively. Thus rational values
alone would not justify applying the induction argument to an
arbitrary CM type. This example concerns only the induction step.

\section{Density and the Torelli locus}\label{sec:geom}
\begin{lemma}\label{lem:sequence}
In any nonempty analytic open subset of \(S\) one can choose a
sequence of Weyl points meeting each open set of a countable base
infinitely often, with the nonzero \(R_T\) supported on pairwise
disjoint sets of irreducible characters.
\end{lemma}
\begin{proof}
At each step prescribe one open set, and let \(F\) be a finite
extension of the Weyl reflex field of \(G\) containing the splitting
fields of all previously chosen tori. By Chai and Oort
\cite[Proposition 5.11(3) and Remark 5.12]{CO} one can choose the
centralizer \(T\) of a rational regular semisimple Lie algebra
element with arbitrary nonempty open real condition in the regular
semisimple locus, such that the Galois action over \(F\) on its
cocharacters still contains \(W\). The disjointness over the
Weyl reflex field in that proposition is essential here.

For the real condition lift a point of the desired open set to
the domain and take a real maximal torus containing its Hodge
morphism. Such a torus exists by extending the real image torus
in its reductive centralizer. Choose a regular element \(v\) of
its Lie algebra. The differential of conjugation from the group
times the Lie algebra of the torus is onto at \((1,v)\), since
the Cartan subalgebra and \([\Lie G,v]\) span \(\Lie G\).
A small real neighborhood therefore has centralizers conjugate
by elements near the identity. Transporting the Hodge morphism
by these conjugations keeps the resulting point in the desired
open set.

Every earlier character is trivial as a representation on
\(\Gal(\Qb/F)\), while each new \(Y_i(T)\) has nontrivial Weyl
action there. This proves disjointness. Repeat over the countable
base, repeating each member infinitely often.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:height}]
Use the sequence of Lemma~\ref{lem:sequence}, indexed from zero.
The rows \(R_{T_j}-R_{T_0}\), \(j\ge1\), are independent by
disjointness and nonvanishing. Thus their height differences are
algebraically independent over \(\PP\) by Corollary~\ref{cor:rows}.
They remain independent over \(\PP(h_0)\) after deleting at most
one difference. Indeed if \(h_0\) is algebraic over the field of all
the differences but transcendental over \(\PP\), take a minimal
finite set of differences over which it is algebraic and exchange
one of them for \(h_0\). In the other cases no deletion is needed.
Adding \(h_0\) now gives the assertion on heights. Deleting finitely
many terms preserves density.

Suppose \(X\) contains infinitely many CM points. By
Andr\'e--Oort for \(\AAc_g\) \cite[Theorem 5.2]{Ts}, their Zariski
closure has a positive-dimensional special component \(S\).
The intersection \(X\cap S\) is dense and constructible in \(S\),
so it contains a nonempty Zariski open subset. Apply the first
assertion there. The converse is immediate.
\end{proof}

\begin{corollary}\label{cor:joint}
Assume both \textup{(C)} and \textup{(A)}. On a sequence as in
Lemma~\ref{lem:sequence}, after deleting at most two terms,
the heights and their exponentials together are algebraically
independent over \(\Qb\).
\end{corollary}
\begin{proof}
The class functions on the original sequence are independent.
In a relation the coefficients sum to zero by evaluation at the
identity, so the fixed part cancels and disjointness applies.
Thus the exponentials are independent by Proposition~\ref{th:exp}.
By \eqref{eq:volume} they are algebraic over \(\PP\), over which
the retained heights are independent. This proves the claim.
\end{proof}

\begin{corollary}\label{cor:torelli}
Fix \(g\ge2\). Each of the following conditions is equivalent to
finiteness, up to isomorphism, of smooth complex curves of genus
\(g\) with CM Jacobian.
\begin{enumerate}
\item The class functions of their Jacobians span a finite-dimensional
rational vector space.
\item There are only finitely many isogeny classes of these Jacobians.
\item Under \textup{(C)}, the exponentials of their heights generate
a field of finite transcendence degree over \(\Qb\).
\item Under \textup{(A)}, their heights generate a field of finite
transcendence degree over \(\PP\).
\end{enumerate}
\end{corollary}
\begin{proof}
The smooth Torelli image is constructible and Torelli distinguishes
the curves \cite[\S1.3]{MO}. If the image contains infinitely many CM points the
same Andr\'e--Oort argument gives a special component with an open
set in the image. The independence of the class functions there,
as in Corollary~\ref{cor:joint}, is unconditional.
The remaining equivalences follow from Theorems~\ref{th:finite},
\ref{th:rank} and~\ref{th:height}, using Proposition~\ref{th:exp}.
\end{proof}

For the large-genus formulation see \cite[Expectation 4.2]{MO}
and \cite[Introduction]{Mo}. The criteria give no uniform upper
bound on any of these ranks on the Torelli locus. In particular
they supply no genus threshold on their own.

\section{Comparison with the proposed period theorems}\label{sec:inputs}
Assumption (C) is a consequence of the usual Grothendieck period
conjecture for abelian varieties in its Mumford--Tate form.
For instance the conditional Theorem~A of \cite{LA}, applied to
the \(1\)-motive of \(B\) over \(\Qb\), gives transcendence degree
\(\dim\MT(B)\). Since \(G_\CC\beta\) in the proof of
Theorem~\ref{th:rank} is irreducible of that dimension and defined
over \(\Qb\), this implies (C).

Assumption (E) is the one-variable consequence of
\cite[Proposition 8.1]{LL} under the hypotheses there. Indeed,
if both \(z\) and \(e^z\) are algebraic over \(\PP\), then
\(dz-d(e^z)/e^z\) vanishes in the field differentials over
\(\PP\), forcing \(e^z\in\Qb^\times\) by that proposition.
This use of relative exponentiation follows the strategy of
\cite[\S9.4]{HJ}. We only require the one-variable statement for
the reversal in Theorem~\ref{th:rank}.

We detail two other implications, both from proposed results of
OpenAI \cite{OA}. Fix one admissible price as in
\cite[\S2.3]{OAI}, and assume the simultaneous realization
of \cite[Theorem 9.2]{OA} with the ordinary comparisons of
\cite[Proposition 37.2]{OA}. Let \(M\) denote the mixed period field
of \cite[\S131]{OA}. The inclusion \(\PP\subset M\) uses the
comparison on algebraic pairs and the description of periods
in \cite[Theorem 12.2.1 and Lemma 12.2.4]{HMS}.
Inverting a comparison matrix does not change its field of entries.

The CM classification in \cite[Proposition 6.2]{OA} concerns
sectors of split representations, distinguishing a primitive
CM type and allowing Artin twists. In \eqref{eq:exact} the
constraint is instead the dimension of a space of averaged
class functions, which can identify different primitive types.

\subsection{The comparison point}
Assume also the archimedean assertion of
\cite[Proposition 50.3]{OA}. Apply it on the tensor category
generated by \(H^1(B)\) with its actual comparison. By
\cite[Definition 9.1]{OA}, morphisms respect the comparison and
the Hodge filtration. Thus the Betti realization with its Hodge
structure is a tensor functor to Hodge structures. In particular
the Betti group on this stage contains the Mumford--Tate group.
Indeed the Hodge morphism acts by tensor automorphisms on the
stage, so its smallest rational algebraic group lies in the
Betti group. The Mumford--Tate group is connected and its action
preserves the component of the comparison point. Genericity of the
actual comparison there implies (C), inverting the comparison to
pass to our convention. No identification of the full Betti group
with a conjectural motivic group is required.

\subsection{Artin rows}
Assume instead the rank formula of \cite[Theorem 131.1]{OA}.
The rational representations in (A) occur in weight zero.
For a finite Galois field realizing them the permutation system
\(H^0(\operatorname{Spec} K)\) contains them by the rational
idempotents of the regular representation. These idempotents are
linear combinations of the automorphisms of the finite scheme.
Absolute irreducibility and distinctness persist for the labels
in the preprint by the faithful adic realization after scalar
extension. The geometric and arithmetic Frobenius conventions
give the same local polynomials here because these rational
finite group representations are self-dual, also on inertia
invariants.

In degree one the proposed rank is the rank of the augmented
rows
\[
 \bigl([U]-[U^\vee(1)],\dim U\bigr).
\]
The two terms in the first coordinate have weights zero and
minus two respectively. Projection to weight zero therefore
recovers the original labels. The finite \(L\)-functions for
the odd labels are regular and nonzero at zero, so the first
logarithmic coefficients are precisely the \(J(\chi)\).
This gives (A) even over \(M\).

One can keep more numbers in this argument. Retain the odd
Artin labels in degree one and the Tate label \(\QQ(1)\) in
every positive degree. These choices are compatible with the
orbits in \cite[Corollary 131.2]{OA}. The coefficients of
\(\log(z\zeta(1+z))\) and \(\gamma+\log(2\pi)\) would then be
jointly independent over \(M\) with those Artin values. Since
\[
 z\zeta(1+z)=1+\sum_{j\ge0}\frac{(-1)^j\gamma_j}{j!}z^{j+1},
\]
the change from the logarithmic coefficients to the Stieltjes
constants \(\gamma_j\) is triangular with nonzero diagonal.
The first one is \(\gamma_0=\gamma\). Hence in
Theorem~\ref{th:height} we may even take as ground field
\(M(\log(2\pi),\gamma_0,\gamma_1,\ldots)\) under this stronger
input. In Corollary~\ref{cor:joint} the heights and their
exponentials can then be taken jointly independent over \(\Qb\)
with \(\log(2\pi)\) and all the \(\gamma_j\).
Here the exponentials are algebraic over \(M\) by
\eqref{eq:volume}, so the independence of the constants over
\(M\) applies to them as coefficients.

\clearpage
\begingroup
\small\raggedright

\endgroup

\end{document}